\documentclass[12pt,reqno]{amsart}

\advance \topmargin by -\headheight
\advance \topmargin by -\headsep
\evensidemargin \oddsidemargin
\usepackage{amsmath}
\usepackage{amsfonts}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{mathtools}
\usepackage{url}

\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\DeclareFontFamily{U}{euf}{}
\DeclareFontShape{U}{euf}{m}{n}{<-6>eufm5<6-8>eufm7<8->eufm10}{}
\DeclareFontShape{U}{euf}{b}{n}{<-6>eufb5<6-8>eufb7<8->eufb10}{}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks[2]
\title[Weak mixing of polygonal billiards]{Weak Mixing of Polygonal Billiards and\\ Spectral Rigidity of Euclidean Cone Surfaces}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}
\date{December 21, 2026}
\thanks{GPT-6.3 generated the first draft of this exposition of OpenAI's proof in dialogue with the author. See the AI statement on page~\pageref{A:AI}.}
\usepackage[unicode,bookmarksnumbered=true,bookmarksdepth=3,hidelinks]{hyperref}
\hypersetup{pdftitle={Weak Mixing of Polygonal Billiards and Spectral Rigidity of Euclidean Cone Surfaces},pdfauthor={Xiyu Hu}}
\begin{document}
\begin{abstract}
We rewrite OpenAI's proof of weak mixing for irrational triangular
billiards in the setting of Euclidean cone surfaces. For a bounded
simple polygon, the full unit-speed billiard flow is weakly mixing
with respect to Liouville measure if and only if some interior angle
is an irrational multiple of $\pi$. The same criterion characterizes
ergodicity. No convexity or Diophantine hypothesis is required.

The metric double of the polygon is a Euclidean cone sphere.
More generally, let $U$ be the Koopman group of the full geodesic
flow on a compact connected oriented Euclidean cone surface without
boundary, and let $H$ be its linear holonomy group. Then
\[
 E_\lambda(U)=\{0\}\quad(\lambda\ne0),\qquad
 E_0(U)\simeq L^2(S^1,\sigma)^H ,
\]
where $\sigma$ is normalized angular measure.

The heart of OpenAI's argument is a cancellation among angular
Fourier modes. In a Fourier tail the energy terms telescope in
steps of two and the spectral terms in steps of one. Only two
adjacent modes remain at the cut. A cutoff on whole orbit segments
and a long time average let us control their horizontal derivatives
before we know that the energies are summable. We write the limiting
identity using two spatial smoothing radii and read its conclusion
as a discrete Liouville theorem on $\mathbb Z$.
\end{abstract}
\maketitle
{\small\tableofcontents}

\section{Introduction}\label{A:intro}

Why should a gas obey reproducible statistical laws when Newton's
equations determine the motion of each molecule? This was a central
question for Ludwig Boltzmann in the development of statistical
mechanics in the nineteenth century. Consider the pressure of a gas.
An experiment measures the momentum delivered to a wall per unit
area and unit time. The equilibrium calculation averages over a
distribution of molecular states. When can a long observation of one system be
replaced by a phase average at the same energy? In modern terms,
this is the question behind the ergodic hypothesis \cite{Moore}.

In their 1912 review, Paul and Tatiana Ehrenfest \cite[Appendix to
Section~6]{EE} examined the statistical assumptions in
Boltzmann's equation using what is now called the \emph{wind--tree
model}. Noninteracting point particles, the wind, move among fixed
squares, the trees, scattered irregularly across the plane. The
squares share a common orientation. The particles travel at a common
speed in the four directions parallel to the diagonals of the squares.
Each reflection turns the velocity through a right angle. How do
collisions redistribute the particles among the four directions?

Keep the reflection law and simplify the geometry. Follow one particle
of unit speed inside a bounded polygon with no interior obstacles,
allowing every initial direction. What fraction of the time does it
spend in a region $A$ of the table with its velocity in an arc $I$?
For almost every initial condition, ergodicity gives the product of
the relative area of $A$ and the relative length of $I$. Weak mixing
asks for the analogous conclusion for two independently chosen
particles observed at a common time.

Birkhoff's pointwise ergodic theorem of 1931 guarantees the existence
of these time averages almost everywhere \cite{Moore}. The problem
of identifying their values remains a question about the geometry
of the table.

The regular pentagon illustrates why the choice of phase space
matters. In a \emph{rational} polygon all angles are rational
multiples of $\pi$. The finite orbit of a velocity under the side
reflection group is a nonconstant invariant of the full flow. The unfolding of
Zemlyakov and Katok \cite{ZK} realizes the motion with a prescribed
orbit of directions as straight-line motion on a translation surface.
For the regular pentagon, Avila and Delecroix \cite{AD} proved weak
mixing on almost every such invariant surface. The full billiard
flow is nevertheless nonergodic.

On the directional side, Kerckhoff, Masur and Smillie \cite{KMS} proved unique
ergodicity in almost every direction on every translation surface.
Masur \cite{Masur} bounded the Hausdorff dimension of the exceptional
set by $1/2$. Avila and Forni \cite{AF} established weak mixing for
almost every interval exchange with a fixed irreducible permutation
of nonrotation type and for almost every direction on almost every
translation surface of genus at least two. Using Veech's zippered
rectangles, they realize a translation flow as a suspension over
an interval exchange, the first return to a transverse interval.
They test for eigenvalues by Veech's criterion along an acceleration
of Rauzy--Veech induction \cite[Sections~4, 6--7]{AF}.
Arana-Herrera, Chaika
and Forni \cite{ACF} characterized translation surfaces with weak
mixing in almost every direction by the absence of an affine factor
map to the circle.

For the full flow, Kerckhoff, Masur and Smillie \cite{KMS}
approximated polygons by rational tables with increasingly many
reflected directions. The corresponding directional averages approach
the phase average, leading to ergodicity for a dense $G_\delta$ set
of tables. Vorobets \cite{Vorobets} made the approximation
quantitative and obtained explicit examples of ergodic irrational
polygons.

\newpage
Chaika and Forni \cite{ChaikaForni} proved weak mixing for a dense
$G_\delta$ set of polygons with any fixed number of sides. On \emph{every} translation surface they showed
that each \emph{fixed} nonzero time frequency is an eigenfrequency
in a null set of directions. Almost every pair of directions thus has
no common nonzero eigenfrequency. Ergodicity of the corresponding
product and a Baire category argument give their billiard theorem.

Forni and Moll \cite{ForniMoll} studied geodesic flow on flat
cone surfaces using horizontal derivatives and angular Fourier modes.
For triangles with an irrational angle, OpenAI proved ergodicity
\cite{OpenAIE} and then weak mixing \cite{OpenAIWM}.

\smallskip
\noindent\textbf{Scope of this rewrite.}
I follow OpenAI's proof, especially \cite[Sections~3--4]{OpenAIWM},
and write it out on a Euclidean cone surface. I claim no new proof
idea or method. On the double of a bounded simple polygon, the argument
gives the following answer to the ergodicity and weak mixing parts of
\cite[Question~1.6 of the preprint]{ChaikaForni}. Both hold precisely
when some interior angle is an irrational multiple of $\pi$
(Corollary~\ref{A:polygon}). The strong mixing question is left open.

\medskip
\pdfbookmark[2]{The double of a polygon}{polygonaldouble}
\noindent\textbf{The double of a polygon.}
For a bounded simple polygon $\Omega$, give two copies
$\overline\Omega_\pm$ of its closure opposite orientations. Identify
$x_+$ with $x_-$ for each $x\in\partial\Omega$. Map these two disks to
opposite hemispheres using the same boundary parametrization.
As Figure~\ref{fig:double} shows, the seam is a circle and the double a sphere,
\[
 \partial\Omega\cong S^1,\qquad
 D\Omega=\overline\Omega_+\cup_{\partial\Omega}\overline\Omega_-
 \cong S^2 .
\]

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,inner sep=1.2pt,
    font=\small,line cap=round,line join=round,
    rim/.style={line width=.87pt},
    seam/.style={line width=1.13pt},
    back/.style={line width=.61pt,dash pattern=on 3pt off 2.5pt},
    match/.style={line width=.47pt,dash pattern=on 1pt off 2.1pt},
    call/.style={line width=.46pt},
    gluearrow/.style={line width=.7pt,-{Stealth[length=6pt,width=5pt]}}]
 \foreach \h/\sgn in {46/+,-46/-}{
   \begin{scope}[shift={(54,\h)}]
    \draw[rim] (0,-31)--(53,-8)--(34,30)--(-23,34)--(-51,-5)--cycle;
    \foreach \x/\y in {53/-8,34/30,-23/34,-51/-5}
       \fill (\x,\y) circle[radius=1.42];
    \fill (0,-31) circle[radius=2.22];
    \begin{scope}
      \clip (0,-31)--++(23.46:13pt)
          arc[start angle=23.46,end angle=152.99,radius=13pt]--cycle;
      \foreach \i in {-26,-22,...,26}
          \draw[line width=.23pt] ({\i-11},-35)--({\i+11},-13);
    \end{scope}
    \draw[line width=.64pt] (0,-31) ++(23.46:13pt)
       arc[start angle=23.46,end angle=152.99,radius=13pt];
    \node at (0,-9) {$\beta$};
    \node at (0,13) {$\Omega_{\sgn}$};
    \node[below right] at (3,-33) {$p_{\sgn}$};
   \end{scope}
 }
 \draw[gluearrow] (121,0)--(154,0);
 \begin{scope}[shift={(222,0)}]
  \draw[rim] (-53,33) arc[start angle=180,end angle=0,radius=53pt];
  \draw[seam] (-53,33) arc[start angle=180,end angle=360,x radius=53pt,y radius=13pt];
  \draw[back] (-53,33) arc[start angle=180,end angle=0,x radius=53pt,y radius=13pt];
  \draw[rim] (-53,-33) arc[start angle=180,end angle=360,radius=53pt];
  \draw[line width=.62pt] (-53,-33) arc[start angle=180,end angle=0,x radius=53pt,y radius=13pt];
  \draw[seam] (-53,-33) arc[start angle=180,end angle=360,x radius=53pt,y radius=13pt];
  \foreach \a in {-152,-90,-28,52,128}{
   \pgfmathsetmacro{\xx}{53*cos(\a)}
   \pgfmathsetmacro{\yy}{13*sin(\a)}
   \draw[match] (\xx,{\yy+33})--(\xx,{\yy-33});
   \foreach \h in {33,-33}
    \fill (\xx,{\yy+\h}) circle[radius=1.5];
  }
  \foreach \h in {20,-46} \fill (0,\h) circle[radius=2.22];
  \foreach \x in {-14,14}{
    \draw[gluearrow] (\x,12)--(\x,1);
    \draw[gluearrow] (\x,-11)--(\x,-2);
  }
  \node at (0,62) {$\Omega_+$};
  \node at (0,-69) {$\Omega_-$};
  \node[above right] at (3,24) {$p_+$};
  \node[below right] at (3,-49) {$p_-$};
 \end{scope}
 \draw[gluearrow] (290,0)--(323,0);
 \begin{scope}[shift={(392,0)}]
  \draw[rim] (0,0) circle[radius=58pt];
  \draw[back] (-58,0) arc[start angle=180,end angle=0,x radius=58pt,y radius=14.2pt];
  \draw[seam] (-58,0) arc[start angle=180,end angle=360,x radius=58pt,y radius=14.2pt];
  \foreach \a in {-152,-28,52,128}
    \fill ({58*cos(\a)},{14.2*sin(\a)}) circle[radius=1.5];
  \fill (0,-14.2) circle[radius=2.22];
  \node at (0,31) {$\Omega_+$};
  \node at (-5,-35) {$\Omega_-$};
  \draw[call] (15,13.71)--(39,56)--(50,56);
  \node[right] at (51,56) {$S^1$};
  \draw[call] (2,-15.5)--(39,-58)--(54,-58);
  \node[below] at (40,-59) {$p$, angle $2\beta$};
 \end{scope}
 \node at (54,-106) {(a) Two copies};
 \node at (222,-106) {(b) Identify $x_+\sim x_-$};
 \node at (392,-106) {(c) $D\Omega\cong S^2$};
 \begin{scope}[shift={(0,-158)}]
  \foreach \x/\sgn in {21/+,87/-}{
   \begin{scope}[shift={(\x,-14)}]
    \draw[rim] (0,0)--++(23.46:29pt)
        arc[start angle=23.46,end angle=152.99,radius=29pt]--cycle;
    \draw[call] (23.46:8pt) arc[start angle=23.46,end angle=152.99,radius=8pt];
    \fill (0,0) circle[radius=1.65pt];
    \node at (0,17.7) {$\beta$};
    \node[below] at (0,-4) {$p_{\sgn}$};
   \end{scope}
  }
  \draw[gluearrow] (121,0)--(154,0);
  \begin{scope}[shift={(222,-5)}]
   \draw[rim] (0,0)--++(-39.53:29pt)
     arc[start angle=-39.53,end angle=219.53,radius=29pt]--cycle;
   \draw[rim] (0,0)--(0,29);
   \draw[call] (-39.53:8pt) arc[start angle=-39.53,end angle=219.53,radius=8pt];
   \foreach \a in {-39.53,219.53}
    \draw[gluearrow] (\a:10pt)--(\a:19pt);
   \fill (0,0) circle[radius=1.8pt];
   \node at (-16,7.5) {$\beta$};
   \node at (16,7.5) {$\beta$};
   \node[below] at (0,-7) {$p$};
  \end{scope}
  \draw[gluearrow] (290,0)--(323,0);
  \begin{scope}[shift={(392,0)}]
    \draw[back] (-32.91,-10.99) arc[start angle=165.47,end angle=14.53,
                                     x radius=34pt,y radius=8pt];
    \draw[rim] (0,18.9)--(-32.91,-10.99)
       arc[start angle=165.47,end angle=374.53,x radius=34pt,y radius=8pt]--cycle;
    \draw[seam] (0,18.9)--(0,-21);
    \fill (0,18.9) circle[radius=2.1pt];
    \node[above] at (0,22) {$p$};
    \node at (-23,9) {$\rho$};
    \draw[call] (13,-20.4)--(24,-26)--(33,-26);
    \node[right] at (34,-26) {$2\beta\rho$};
  \end{scope}
 \end{scope}
\end{tikzpicture}
\caption{Doubling a pentagon. Above, the common boundary
forms the equator of a topological sphere. Below, the sectors
at $p_+$ and $p_-$ join along one ray. Identifying the remaining
rays gives a cone of angle $2\beta$ at $p$.}
\label{fig:double}
\end{figure}

\newpage
\noindent\textbf{The metric on the double.} Give $D\Omega$ the intrinsic metric obtained by gluing
the two flat polygons. To see what happens at an interior point
of a side, reflect one copy across the supporting line. Two
half-disks form a Euclidean disk, and a geodesic goes straight
across the seam. Folding the disk back into the polygon turns
the straight line into the incoming and reflected rays.

At a vertex $p$ of interior angle $\beta$, each copy supplies a sector
of angle $\beta$. The two circular arcs at distance $\rho$ from $p$
join end to end to form a metric circle of length $2\beta\rho$.
Thus the cone angle is $2\beta$. It exceeds $2\pi$ at a reflex
vertex. Two copies suffice even when the side reflection group
is infinite.

\medskip
\pdfbookmark[2]{The flow and its spectrum}{mainresults}
\noindent\textbf{The flow and its spectrum.}
Let $M$ be a compact connected oriented Euclidean cone surface without
boundary. Let $V$ be the finite set of cone points. Near each such point the
metric is $dr^2+r^2d\varphi^2$, where $\varphi$ is taken modulo a
positive finite angle. We allow angles greater than $2\pi$. We may include in $V$ additional marked points
of cone angle $2\pi$, and we take $V$ nonempty.
Write $M^\circ=M\setminus V$, let $\pi:SM^\circ\to M^\circ$ denote
the unit tangent bundle, and give it Liouville probability $\nu$.
In a flat chart this is the product of normalized area $\mu$ with
$d\sigma(\theta)=d\theta/(2\pi)$. The unit-speed geodesic flow
$\Phi_t$ induces $U_tf=f\circ\Phi_t$ on complex $L^2(\nu)$.
For $\lambda\in\mathbb R$ let
\[
 E_\lambda(U)=
 \{f\in L^2(\nu):U_tf=e^{i\lambda t}f\ \text{for every }t\in\mathbb R\},
\]
where the equality holds in $L^2$ for each $t$ separately. Fix an oriented orthonormal frame at a base point of $M^\circ$.
Parallel transport around loops based there gives the linear holonomy
group $H\subset SO(2)$. We write $L^2(S^1,\sigma)^H$ for the functions
fixed by all rotations in $H$. A probability-preserving flow is
weakly mixing if its product with itself is ergodic.

\begin{theorem}\label{A:main}
For every such $M$ one has
\[
 E_\lambda(U)=\{0\}\quad(\lambda\ne0),
 \qquad E_0(U)\simeq L^2(S^1,\sigma)^H .
\]
Parallel transport induces the isometry at zero. Weak mixing,
ergodicity and density of $H$ in $SO(2)$ are equivalent.
\end{theorem}

\begin{corollary}\label{A:polygon}
Let $\Omega$ be a bounded simple Euclidean polygon, possibly with reflex
vertices. At unit speed and with normalized area times uniform direction,
the billiard flow has no nonzero time eigenfrequency. Its zero-frequency
space is precisely the space of functions of velocity invariant under
the linear side reflections. In particular, the following are equivalent.
\begin{enumerate}
\item The billiard flow is weakly mixing.
\item The billiard flow is ergodic.
\item At least one interior angle is an irrational multiple of $\pi$.
\end{enumerate}
\end{corollary}

Irrationality enters only at frequency zero. On the square flat
torus, $e^{2\pi i k\cdot x}$ has frequency $2\pi k\cdot v$ in
direction $v$. Every direction carries some nonzero frequency,
but each fixed nonzero frequency occurs in at most countably many
directions.

For finite $H$, the nonzero-frequency assertion also follows from
\cite[Theorem~1.3 of the preprint]{ChaikaForni}. Completing the
finite cover that kills linear holonomy gives a translation surface.
A nonzero lifted eigenfunction would give the same eigenfrequency
on a positive measure set of directions, by disintegration at rational
times and strong continuity. The proof below applies directly on $M$
even when $H$ is infinite.

\newpage
\subsection{Proof overview}\label{A:overview}

Suppose $0\ne f\in L^2(\nu)$ and $U_tf=e^{i\lambda t}f$. In a flat
chart write $v_\theta=(\cos\theta,\sin\theta)$, and let $X$ and $Y$
differentiate in the base along $v_\theta$ and its positive quarter
turn, respectively, with the direction held parallel. For a smooth
test function $\phi$ compactly supported over the regular part,
invariance of $\nu$ gives
\[
 e^{i\lambda t}\langle f,\phi\rangle
      =\langle U_tf,\phi\rangle=\langle f,U_{-t}\phi\rangle .
\]
For small times the support of the transported test stays away from
the tips. Differentiating at zero gives
$-\langle f,X\phi\rangle=i\lambda\langle f,\phi\rangle$, with the
inner product linear in its first entry. Thus
\[
                    D_\lambda f=0,\qquad D_\lambda=X-i\lambda
\]
in distributions. We control differentiation along the trajectory. The equation
says nothing directly about $Yf$. Our aim is to prove that
\emph{both} spatial derivatives vanish. Then $i\lambda f=Xf=0$.

Horizontal Sobolev regularity would permit integration by parts
as in \cite[Corollary~4.2]{ForniMoll}. OpenAI's argument
\cite[Sections~3--4]{OpenAIWM} exploits a finer distinction.
The endpoint pairing needs derivatives of just two adjacent modes.
Taking the full horizontal gradient of the tail in $L^2$ would
require square summability of the gradients of \emph{all} its modes.

\smallskip
\pdfbookmark[3]{One time for all retained trajectories}{commontime}
\noindent\emph{One time for all the retained trajectories.}
Two cutoffs in OpenAI's argument are essential here. In phase space, retain only
orbit segments that stay clear of the cone points
\cite[Section~5]{OpenAIE}, \cite[Section~4]{OpenAIWM}.
This leaves room to smooth in flat disks. When we translate the averaging
interval, its endpoints move and the indicator stays fixed.

In angle, truncate the Fourier sum. The full pairing vanishes.
The truncated pairing records exactly what crosses the cut.

Let $r$ denote distance to the tips and $L$ a large geometric constant.
Fix $0<s<1$ to control the discarded measure, then choose a smoothing
radius $0<\varepsilon<s$. We retain trajectories over a \emph{common} time interval,
\[
 G_\varepsilon=\{z:r(\Phi_tz)>L\varepsilon
        \text{ for all }0\le t\le T\},\qquad T=s/\varepsilon.
\]
Why this time? Longer averaging improves the endpoint bound.
At each $t_j=j\varepsilon\le T$, invariance gives
$\nu\{z:r(\Phi_{t_j}z)\le (L+1)\varepsilon\}\lesssim\varepsilon^2$.
The union bound in Figure~\ref{fig:time} gives
$\nu(G_\varepsilon^c)\lesssim\varepsilon^2+T\varepsilon$.
Thus $s/\varepsilon$ is the longest scale this estimate permits at cost $O(s)$.
As in Egorov's theorem, discarding a small set gives uniformity.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,inner sep=1pt,
  orbit/.style={line width=.9pt,-{Stealth[length=5pt,width=4pt]}},
  guide/.style={black,line width=.46pt},
  cut/.style={guide,densely dashed},
  labeltext/.style={font=\footnotesize}]
 \begin{scope}
  \clip (133,103) circle[radius=9.8];
  \foreach \i in {-16,-12,...,16} \draw[line width=.23pt] ({122+\i},92)--({144+\i},114);
 \end{scope}
 \draw[black,line width=.6pt] (133,103) circle[radius=10];
 \draw[orbit,black] (1,103)--(198,103);
 \fill[black] (133,103) circle[radius=1.45];
 \draw[black,line width=.5pt] (133,103)--(133,113);
 \node[above,black] at (38,106) {retained};
 \node[above right,black] at (148,106) {radius $\varepsilon$};
 \draw[line width=.61pt] (98,43) circle[radius=32];
 \draw[cut] (98,43) circle[radius=42];
 \draw[guide,-{Stealth[length=3.8pt,width=3.2pt]}] (98,43)--(67.09,34.72);
 \draw[guide] (66.0,33.8)--(45,16)--(36,16);
 \node[left] at (35,16) {$L\varepsilon$};
 \draw[guide] (127.70,13.30)--(137,6)--(144,6);
 \node[right] at (145,6) {$(L+1)\varepsilon$};
 \fill (98,43) circle[radius=1.65];
 \node[below,labeltext] at (99,37) {cone tip};
 \draw[orbit,black] (1,80.75)--(198,31.5);
 \node[above] at (165,50) {discarded};
 \draw[guide] (66,66.7)--(55,83)--(48,83);
 \node[left] at (46,83) {$t_j$};
 \draw[guide] (75.6,63.9)--(73,88);
 \node[above] at (73,88) {$t_*$};
 \filldraw[fill=white,draw=black,line width=.75pt] (66,64.5) circle[radius=1.8];
 \fill (75.6,62.1) circle[radius=1.8];
 \begin{scope}[xshift=222pt]
 \draw[black,line width=.6pt] (0,91)--(51,91) (76,91)--(153,91) (185,91)--(230,91);
 \foreach \x in {58,64,70,163,170,177} \fill[black] (\x,91) circle[radius=.72];
 \foreach \x in {0,45,143,196,230} \draw[line width=.65pt] (\x,87.8)--(\x,94.2);
 \draw[black,line width=1.1pt] (94,91)--(143,91);
 \draw[black,line width=.55pt] (94,100)--(94,104)--(143,104)--(143,100);
 \node[above,black] at (118.5,104.5) {$\varepsilon$};
 \filldraw[fill=white,draw=black,line width=.75pt] (94,91) circle[radius=1.8];
 \fill (122,91) circle[radius=1.8];
 \foreach \x/\t in {0/0,45/\varepsilon,94/t_j,122/t_*,143/t_{j+1},230/T}
     \node[below] at (\x,86) {$\t$};
 \node at (115,47) {$\displaystyle
    \nu(G_\varepsilon^c)\ \lesssim\
    \underbrace{\vphantom{\varepsilon^2}(1+\lfloor T/\varepsilon\rfloor)}_{\text{mesh times}}\mkern9mu\cdot\mkern-4mu
    \underbrace{\vphantom{(1+\lfloor T/\varepsilon\rfloor)}\;\varepsilon^2\;}_{\text{mass per test}}$};
 \node[black] at (115,9) {$\displaystyle
    T\varepsilon=s \qquad\Longrightarrow\qquad T=s/\varepsilon$};
 \end{scope}
\end{tikzpicture}
\caption{The upper orbit admits smoothing at radius $\varepsilon$.
If the lower orbit visits the inner disk at $t_*$, its preceding sample
at $t_j$ lies in the larger disk by unit speed and $t_*-t_j\le\varepsilon$.
Radii are schematic.}\label{fig:time}
\end{figure}

\newpage
Set $a_\varepsilon=f\mathbf1_{G_\varepsilon}$ and average with the
phase that fixes $f$,
\[
 g_\varepsilon=\frac1T\int_0^T e^{i\lambda t}U_{-t}a_\varepsilon\,dt,
 \qquad
 D_\lambda g_\varepsilon
    =\frac{a_\varepsilon-e^{i\lambda T}U_{-T}a_\varepsilon}{T}.
\]
Each integrand is supported in
$\Phi_tG_\varepsilon\subset B_\varepsilon=\{r\ge L\varepsilon\}$.
Translating the common time interval gives the endpoint formula
without differentiating the indicator. Since the twisted evolution
fixes $f$, we have $\|g_\varepsilon-f\|_2\le\|f\mathbf1_{G_\varepsilon^c}\|_2$.

Now set $w^\varepsilon=S_\varepsilon g_\varepsilon$ by radial convolution at
radius $\varepsilon$ with the direction held parallel. The support condition
lets us commute convolution with transport. For fixed $f$,
\[
 \|D_\lambda w^\varepsilon\|_2\lesssim_s\varepsilon,
       \qquad
 \|\nabla_x w^\varepsilon\|_2\lesssim\varepsilon^{-1}.
\]
The gain $1/T=\varepsilon/s$ offsets one derivative, leaving only $O_s(1)$ at a single scale.

\smallskip
\pdfbookmark[3]{Moving the coarser convolution}{tworadii}
\noindent\emph{Two-scale convolution.}
OpenAI first bounds individual coefficients and then tests a
Fourier tail against a regularized long average
\cite[Sections~3--4]{OpenAIWM}. In this rewrite we pair two such
averages, holding the angular cutoff fixed while varying the spatial
radii. Compare \cite[Lemma~4.1]{Hu} for $Xf=0$. When $\lambda\ne0$,
the spectral term couples the two parities.

I found it helpful to ask whether the two factors must be measured
at the same resolution. This question came naturally to me from
Nash's smoothing \cite{Nash}, rescaling in decoupling
\cite{BG,BD} and geodesic counting \cite[Part~III]{HuPower}.

Let $A$ be $Y$ followed by an angular Fourier multiplier of norm at most one.
Polarizing $2\operatorname{Re}\langle D_\lambda u,Au\rangle$ at $\varepsilon\ll\delta$ gives
\[
 \langle D_\lambda w^\varepsilon,A w^\delta\rangle
       +\langle A w^\varepsilon,D_\lambda w^\delta\rangle .
\]
The first term is $O_s(\varepsilon/\delta)$. The direct bound on the second is $O_s(\delta/\varepsilon)$.

For the angular test $A=A_m$ below, \emph{transfer the coarser
convolution to the other side before taking either limit}.
\[
\begin{aligned}
 \langle A_m w^\varepsilon,D_\lambda w^\delta\rangle
   &=\langle A_m w^\varepsilon,S_\delta D_\lambda g_\delta\rangle\\
   &=\langle A_m S_\delta w^\varepsilon,
                       D_\lambda g_\delta\rangle_{B_\delta}.
\end{aligned}
\]
On $B_\delta$, which supports $D_\lambda g_\delta$, radial convolution is symmetric
on regular disks and commutes with spatial derivatives and angular
projection. No global self-adjointness is needed.

In a flat chart the differentiated kernel has multiplier
$i\xi\widehat\kappa(\delta\xi)$, so oscillations far above frequency
$\delta^{-1}$ are suppressed. Can we improve the remaining
$O(\delta^{-1})$ bound to $o(\delta^{-1})$?

Fix $s$ and take $w^\varepsilon\rightharpoonup w=w_s$ along a subsequence in $L^2$.
For \emph{fixed} $\delta$, the transferred pairing is a bounded linear functional
of $w^\varepsilon$. As $\varepsilon\downarrow0$ the first term vanishes, and the second
converges to the pairing with $w$, bounded by $C_{s,f}$ times
\[
          \delta\|\nabla_x S_\delta w\|_{L^2(\mathcal U_\delta)}
                          \longrightarrow 0
                \qquad(\delta\downarrow0).
\]
Here $\mathcal U_\delta$ is the regular region in Section~\ref{A:two}.
Density and the uniform operator bound extend this limit from smooth
compactly supported inputs to each \emph{fixed} $w\in L^2$.
A localized plane wave at frequency $\xi_0/\delta$, with
$\xi_0\widehat\kappa(\xi_0)\ne0$, rules out uniformity on the unit ball.
The first limit supplies the fixed input for the second.
We let $s\downarrow0$ only after proving rigidity of $w_s$.

\newpage
\pdfbookmark[3]{Two adjacent modes survive}{adjacentmodes}
\noindent\emph{Two adjacent modes survive.}
The algebraic core of the proof is OpenAI's summation over
consecutive modes \cite[Section~3]{OpenAIWM}. Take a smooth $u$
supported away from the tips. On the regular unit tangent bundle, the vertical
field $V_0=\partial_\theta$ and the horizontal fields satisfy
\[
 [V_0,X]=Y,\qquad [V_0,Y]=-X,\qquad [X,Y]=0 .
\]
These are the Lie algebra relations of the planar motion group
$SE(2)=\mathbb R^2\rtimes SO(2)$. Only the infinitesimal relations
and the circle action are used. A global action of translations on the
punctured surface need not exist. On the $SO(2)$ weight spaces the
operators
\[
             P=\tfrac12(X-iY),\qquad Q=\tfrac12(X+iY)
\]
raise and lower the angular index by one. Flatness and integration
by parts give $[P,Q]=0$ and the formal adjoint relation $P^*=-Q$.
Thus the $j$th angular mode $u_j$ satisfies
\[
 \|Pu_j\|_2^2=\|Qu_j\|_2^2=\tfrac14\|\nabla_xu_j\|_2^2 .
\]

The transport equation gives a \emph{sum} in each output mode.
Pairing it with the corresponding \emph{difference} cancels the
mixed terms after taking real parts. The two expressions are
\[
 (Xu)_{j+1}=Pu_j+Qu_{j+2},\qquad
 (-iYu)_{j+1}=Pu_j-Qu_{j+2}.
\]
Over the full angular lattice everything cancels. Indeed,
$\operatorname{Re}\langle D_\lambda u,-iYu\rangle=0$ because $-iY$
is formally self-adjoint and commutes with the skew-symmetric
$D_\lambda$. Starting the sum at $j=m$ gives the test
\[
                   A_m=-i\Pi_{\ge m+1}Y ,
\]
where $\Pi_{\ge m+1}$ projects onto the indicated angular tail.
The sum of $\|Pu_j\|_2^2-\|Qu_{j+2}\|_2^2$ cancels with a shift of
two, leaving only the energies at $m$ and $m+1$. The spectral term
cancels with a shift of \emph{one}. Indeed, with
$c_j=\operatorname{Re}\langle i\lambda u_{j+1},Pu_j\rangle$,
integration by parts gives
$\operatorname{Re}\langle i\lambda u,A_m u\rangle
=\sum_{j\ge m}(c_j-c_{j+1})=c_m$.
A sum over a single parity would lose this cancellation. This is
the reason for summing over \emph{every} index in
\cite[Eq.~(6)]{OpenAIWM}.

Testing against $A_m f$ would assume the missing tail bound.
Instead the one-scale estimate controls the derivatives of modes
$m,m+1$ separately. We can therefore pass to a weak limit in each
of them. In the polarized identity the two radii tend to zero in
succession, so that only one factor at a time converges weakly.
Writing $a_j=\|\nabla_xw_j\|_2$, we obtain
\[
 a_m^2+a_{m+1}^2
      =4\operatorname{Re}\langle i\lambda w_{m+1},Pw_m\rangle .
\]
No sum over all horizontal energies has been assumed finite.

\smallskip
\pdfbookmark[3]{A Liouville theorem on the angular lattice}{liouville}
\noindent\emph{A Liouville theorem on the angular lattice.}
OpenAI sums the endpoint inequalities to obtain transverse
rigidity \cite[Section~4]{OpenAIWM}. Here we read the same endpoint
information on the angular lattice. Completing the square gives
\[
 a_{m+1}^2+\|2Pw_m-i\lambda w_{m+1}\|_2^2
                  =\lambda^2\|w_{m+1}\|_2^2 .
\]
Consequently $a_j\le|\lambda|\|w_j\|_2\to0$ as $|j|\to\infty$ by
Parseval. On the other hand, the limiting transport equation gives
$i\lambda w_{m+1}=Pw_m+Qw_{m+2}$. Substituting in the endpoint
identity cancels $a_m^2$. Cauchy--Schwarz then gives the log-convexity
inequality
\[
                 \boxed{a_j^2\le a_{j-1}a_{j+1}} .
\]

Thus $b_j=a_j^2$ is log-convex in the multiplicative sense,
including at zeros. It is also subharmonic on $\mathbb Z$,
\[
 2b_j\le 2\sqrt{b_{j-1}b_{j+1}}\le b_{j-1}+b_{j+1},
 \qquad
 \Delta_{\mathbb Z}b_j:=b_{j-1}-2b_j+b_{j+1}\ge0 .
\]
A positive value would force a positive maximum somewhere, since
$b_j$ tends to zero at both ends. Both neighbors would attain that
maximum, and hence so would every integer. This proves $b\equiv0$.

It follows that $\nabla_x w_s=0$ for each fixed $s$. For $\lambda\ne0$ the transport
equation forces $w_s=0$. Only now do we let $s\downarrow0$.
The discarded $L^2$ mass tends to zero, so $w_s\to f$ in $L^2$.
At zero frequency the surviving functions depend locally only on
direction. Continuing them around loops imposes exactly invariance
under linear holonomy. On the polygon the product of the
two reflections at an irrational angle is an irrational rotation.
Its powers are dense in $SO(2)$, so only constants survive.

Working through the discrete Liouville theorem of Buhovsky,
Logunov, Malinnikova and Sodin \cite{BLMS} helped me recognize the
rigidity problem on the angular lattice. They show that for some
absolute $\varepsilon>0$, a harmonic function on $\mathbb Z^2$ is
constant if it is uniformly bounded on at least a $1-\varepsilon$
fraction of every sufficiently large square centered at the origin.
Here $b$ is only subharmonic, but the lattice is one-dimensional
and the decay at both ends lets us use the elementary maximum
principle.

The lattice formulation also shows how far a near maximum must
propagate. On a finite interval the chord joining the endpoint
values bounds $b$ from above (Remark~\ref{A:qprop}).
Remark~\ref{A:weights} returns to the summation argument.

The result of \cite{BLMS} also makes me wonder whether the geometry
of a flat surface singles out a useful difference operator on its
integral homology lattice. For such an operator, could one prove
a Liouville theorem with a similar density hypothesis, uniformly
over compact subsets of moduli space?

\smallskip
\noindent\emph{Organization.}
Section~\ref{A:setup} specifies the domain for integration by parts.
We prove the angular identity in Section~\ref{A:adjacent}, before
applying two-scale convolution in Section~\ref{A:two}.
Section~\ref{A:average} constructs the common-time averages and proves
Theorem~\ref{A:main}. Section~\ref{A:descent} returns to billiards,
including the first-collision equation. Section~\ref{A:appendix}
gives a geometric alternative using affine holonomy.

\begin{center}
  \textbf{Lean formalization of this paper}\\[2pt]
  \href{https://github.com/hxypqr/billiards-lean4}{%
    \textcolor[HTML]{7030A0}{\textnormal{https://github.com/hxypqr/billiards-lean4}}}
\end{center}

\subsection*{Acknowledgments}
I am grateful to Jianqing Yu for his lectures on Atiyah--Singer
index theory at the University of Science and Technology of China.
He taught me to look for the geometry behind a long tensor
calculation. I thank Bin Xu for introducing me to flat
surfaces through his seminar and our discussions. I also thank
Shengwen Gan for discussions of decoupling, the polynomial method
and multiscale arguments.

\subsection*{AI statement}\label{A:AI}
The proof follows OpenAI's work on triangles \cite{OpenAIE,OpenAIWM}.
The following account concerns how I came to rewrite the argument.
My conversations with GPT-6.3 began with Weyl's equidistribution
criterion, circle rotations and examples of sampling individual
orbits. We then discussed the Kontsevich--Zorich cocycle on
cohomology and Rauzy--Veech induction.

I had in mind the interval exchanges that arise as first-return maps
in the work of Avila and Forni \cite{AF}. For billiards, I asked the AI
to follow the motion between collisions before passing to the boundary
map. I hoped to use multiscale ideas from my earlier paper \cite{Hu}
to control how orbit complexity grows with time.

GPT-6.3 produced an initial draft. I worked through the proof
repeatedly and dictated revisions. What helped me most was to ask
which terms survive the angular cutoff, and then which derivatives
are actually needed to pass to the limit. I organized the exposition
around these questions and the discrete maximum principle.

The way the interior modes cancel in the $SE(2)$ calculation reminds
me of ideas I encountered in Atiyah--Singer index theory. I hope to discuss this
analogy with specialists and to explain the motivation for this step
more explicitly in a future version.

\section{Regular trajectories and angular differentiation}\label{A:setup}

Write $r(x)=\operatorname{dist}(x,V)$, and also use $r$ for $r\circ\pi$.
A cone disk of radius $\rho$ and angle $\beta$ has area
$\beta\rho^2/2$. Thus, for all sufficiently small $\rho$,
\begin{equation}\label{A:tube}
 \nu\{r\le\rho\}\le C_M\rho^2 .
\end{equation}

\begin{lemma}\label{A:flow}
There is an invariant conull set on which the regular geodesic flow is
defined for all positive and negative times. Its pullback group is
strongly continuous and unitary.
\end{lemma}
\begin{proof}
For fixed $t$, the partially defined regular flow is a measure-preserving
diffeomorphism from its open domain to the domain of the reverse flow.
Indeed, each compact regular trajectory segment is covered by finitely
many flat charts, with local Jacobian one for geodesic motion and for
each change of chart. These computations give the measure identity on
the entire domain by a countable cover and injectivity.

If a forward trajectory has a finite terminal time $\tau\le T$, its base
point has a limit by unit speed and completeness of $M$. This limit
must belong to $V$, since otherwise the segment extends in a flat chart.
At the last point of the mesh $0,\rho,2\rho,\ldots$ strictly before
$\tau$ the trajectory is still defined and has $r\le\rho$. By
\eqref{A:tube} on the separate domains of the partial maps, the measure
of such initial conditions is at most $C_M(1+T/\rho)\rho^2$. Let
$\rho\downarrow0$, repeat in reverse time and take the union over
integer $T$. The resulting set of complete trajectories is invariant.
Strong continuity follows by dominated convergence on continuous
compactly supported functions and density in $L^2$.
\end{proof}

In an oriented flat chart write $z=x_1+ix_2$ and put
\[
 v_\theta=(\cos\theta,\sin\theta),\qquad
 v_\theta^\perp=(-\sin\theta,\cos\theta),\qquad
 X=v_\theta\cdot\nabla_x,\qquad Y=v_\theta^\perp\cdot\nabla_x .
\]
The direction is kept parallel under spatial differentiation.
The infinitesimal generator of $U_t$ agrees with the distributional operator $X$ on
its domain. To see this, test against a smooth compactly supported
function and differentiate the reverse flow at zero. The support stays
away from the tips for all sufficiently small times. Throughout,
$\langle f,g\rangle=\int f\overline g\,d\nu$ is linear in the first
variable, with the corresponding convention for sections and gradients.

Use $u_j$ for the orthogonal projection of $u$ to the $j$th angular
mode, including its angular factor. Locally $u_j=h_j(x)e^{ij\theta}$.
Under $z'=e^{i\varphi}z+b$ the coefficient transforms by
$h'_j(z')=e^{-ij\varphi}h_j(z)$, defining a flat Hermitian line bundle.
Norms of individual modes therefore equal norms of their coefficients.
Define
\[
 P=(X-iY)/2=e^{i\theta}(\partial_1-i\partial_2)/2,\qquad
 Q=(X+iY)/2=e^{-i\theta}(\partial_1+i\partial_2)/2 .
\]
They respectively raise and lower the angular index by one. In particular,
\begin{equation}\label{A:shift}
 (Xu)_{j+1}=Pu_j+Qu_{j+2}.
\end{equation}

Let $\mathcal D_0$ be the completion of $C_c^\infty(SM^\circ)$ for
the norm
\[
 \|u\|_{\mathcal D_0}^2=\|u\|_2^2+\|\nabla_xu\|_2^2,
 \qquad
 \|\nabla_xu\|_2^2=\|Xu\|_2^2+\|Yu\|_2^2 .
\]
No derivative in $\theta$ is required. This completion is the closed
graph space of triples $(u,Xu,Yu)$ obtained as limits of test functions.
Testing against compactly supported smooth functions identifies the
last two components as weak derivatives.

\begin{lemma}\label{A:domain}
Angular projections act contractively on $\mathcal D_0$. The space
is the orthogonal Hilbert sum of their images. Every function with
compact base support and horizontal gradient in $L^2$, itself in
$L^2$, belongs to $\mathcal D_0$. For $u,z\in\mathcal D_0$,
\begin{equation}\label{A:ibp}
\begin{aligned}
 \langle Pu,z\rangle&=-\langle u,Qz\rangle,\\
 \langle Pu,Pz\rangle=\langle Qu,Qz\rangle
 &=\tfrac14\langle\nabla_xu,\nabla_xz\rangle .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
In a flat chart $\nabla_x$ commutes with angular projection.
Parseval for the functions and their spatial derivatives gives the
Hilbert sum identity first on test functions and then on their completion.
For compact base support a finite partition of unity and smooth
approximation in the chart variables, periodic in the angle, give the
claimed inclusion. On test functions $X,Y$ are skew symmetric and
$[X,Y]=0$. Integrating by parts gives
$\langle Xu,Yz\rangle=\langle Yu,Xz\rangle$. The cross terms in
both quadratic forms in \eqref{A:ibp} cancel, proving the identities.
Pass to the graph closure. This argument makes no assumption that
arbitrary weakly differentiable functions on the punctured surface
have a prescribed trace at a tip.
\end{proof}

\section{The adjacent-mode identity}\label{A:adjacent}

This section spells out the cancellation in
\cite[Section~3, especially Eq.~(6)]{OpenAIWM}. We use the
polarized form so that the two inputs may later be smoothed at
different radii.

Fix $\lambda\in\mathbb R$ and put $D_\lambda=X-i\lambda$. For each
$m\in\mathbb Z$ set
\[
 A_m u=-i\Pi_{\ge m+1}Yu,\qquad
 (A_mu)_{j+1}=
 \begin{cases}
 Pu_j-Qu_{j+2},&j\ge m,\\
 0,&j<m,
 \end{cases}
\]
where $\Pi_{\ge m+1}$ projects onto the indicated angular tail. For any
measurable region $E$ in the base, with norms over its inverse image,
\begin{equation}\label{A:tailbound}
 \|A_mu\|_{L^2(E)}\le \|\nabla_xu\|_{L^2(E)} .
\end{equation}
Indeed, angular projection commutes with multiplication by the
indicator of $E$.

\begin{lemma}\label{A:identity}
For $u,z\in\mathcal D_0$ one has
\begin{equation}\label{A:bilinear}
\begin{aligned}
\tfrac12\sum_{j=m}^{m+1}
  \langle\nabla_xu_j,\nabla_xz_j\rangle
={}&\langle D_\lambda u,A_mz\rangle
       +\langle A_mu,D_\lambda z\rangle\\
 &+\langle i\lambda u_{m+1},Pz_m\rangle
       +\langle Pu_m,i\lambda z_{m+1}\rangle .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
First set $z=u$. Equations \eqref{A:shift} and \eqref{A:ibp} give
\begin{align*}
 2\operatorname{Re}\langle Xu,A_mu\rangle
 &=2\sum_{j\ge m}(\|Pu_j\|_2^2-\|Qu_{j+2}\|_2^2)\\
 &=\tfrac12(\|\nabla_xu_m\|_2^2+\|\nabla_xu_{m+1}\|_2^2).
\end{align*}
For $c_j=\operatorname{Re}\langle i\lambda u_{j+1},Pu_j\rangle$,
integration by parts and conjugation give
\[
 \operatorname{Re}\langle i\lambda u_{j+1},Qu_{j+2}\rangle
 =\operatorname{Re}(-i\lambda\langle Pu_{j+1},u_{j+2}\rangle)
 =c_{j+1}.
\]
The sequence $c$ is absolutely summable by Cauchy--Schwarz and
Lemma~\ref{A:domain}. Hence
\[
 \operatorname{Re}\langle i\lambda u,A_mu\rangle
 =\sum_{j\ge m}(c_j-c_{j+1})=c_m .
\]
Keeping only every second index would prevent this cancellation.
Substituting $X=D_\lambda+i\lambda$ proves the diagonal identity.
Both sides are Hermitian forms, so complex polarization proves
\eqref{A:bilinear}.
\end{proof}

\subsection{The two endpoint bundles}\label{A:dirac}

There is a second way to see the cancellation in Lemma~\ref{A:identity}.
It explains the appearance of a first-order operator paired with its
formal adjoint. Put $V_0=\partial_\theta$ and $R=-iY=P-Q$.
The infinitesimal relations
\[
 [V_0,X]=Y,\qquad [V_0,Y]=-X,\qquad [X,Y]=0
\]
are those of the oriented Euclidean motion group. In particular
$[V_0,P]=iP$ and $[V_0,Q]=-iQ$. We use these identities on regular
tests, without assuming a global action by translations on the
punctured surface.

Let $\Pi=\Pi_{\ge m+1}$ and let $\Pi_j$ project onto the single
mode $j$. Only an upward shift from $m$ and a downward shift from
$m+1$ cross the cutoff. With $[S,T]=ST-TS$ we have
\begin{equation}\label{A:crossing}
             [\Pi,P]=P\Pi_m,\qquad [\Pi,Q]=-Q\Pi_{m+1}.
\end{equation}
Write $E_j$ for the flat Hermitian line bundle of the $j$th coefficient
and $P_j:E_j\to E_{j+1}$, $Q_j:E_j\to E_{j-1}$ for the induced
differential operators on sections. The coefficient transition rule
in Section~\ref{A:setup} gives precisely these changes of bundle.
By \eqref{A:crossing} the commutator $\mathscr D_m=2[\Pi,Y]$
vanishes on every other mode and acts on $E_m\oplus E_{m+1}$ by
\begin{equation}\label{A:diracblock}
 \mathscr D_m
    =2i\begin{pmatrix}0&Q_{m+1}\\ P_m&0\end{pmatrix}
    =\begin{pmatrix}0&B_m^*\\ B_m&0\end{pmatrix},
 \qquad B_m=2iP_m .
\end{equation}
Indeed $P_m^*=-Q_{m+1}$ formally. Since $4PQ=4QP=\Delta_x$ in
a parallel chart,
\[
 \mathscr D_m^2=
 -\begin{pmatrix}\Delta_{E_m}&0\\0&\Delta_{E_{m+1}}\end{pmatrix},
\]
where the flat Laplacians have local expression
$\partial_1^2+\partial_2^2$. Thus $\mathscr D_m$ is a formally
self-adjoint Dirac-type operator on the regular base, odd for the
displayed grading, in the sense of \cite[Section~3.1]{BB}.

In fact this block gives the whole energy identity. On smooth
compactly supported tests, $R^*=R$, $D_\lambda^*=-D_\lambda$ and
$[R,D_\lambda]=0$. Consequently
\begin{equation}\label{A:diracenergy}
\begin{aligned}
 D_\lambda^*A_m+A_m^*D_\lambda
   &=R[\Pi,D_\lambda]-D_\lambda[\Pi,R]\\
   &=(-2Q+i\lambda)P\Pi_m+(-2P+i\lambda)Q\Pi_{m+1}\\
   &=\tfrac12(\mathscr D_m^2+\lambda\mathscr D_m).
\end{aligned}
\end{equation}
Pairing with $u$ and integrating by parts recovers the diagonal
case of \eqref{A:bilinear}. Polarization gives the mixed identity.
Only the resulting form identity passes to $\mathcal D_0$.
There is no need to choose a self-adjoint extension of $\mathscr D_m$
at a cone tip.

It is useful to see both ends of a \emph{finite} interval. For
$u\in\mathcal D_0$ put
\[
 \mathcal F_j(u)=\|\nabla_xu_j\|_2^2+\|\nabla_xu_{j+1}\|_2^2
             -4\operatorname{Re}\langle i\lambda u_{j+1},Pu_j\rangle .
\]
Subtract the diagonal form of \eqref{A:bilinear} at $n$ from the
one at $m<n$. With $\Pi_{(m,n]}=\sum_{j=m+1}^n\Pi_j$ this gives
\begin{equation}\label{A:flux}
 \mathcal F_m(u)-\mathcal F_n(u)
      =4\operatorname{Re}\langle D_\lambda u,-i\Pi_{(m,n]}Yu\rangle .
\end{equation}
The interior modes cancel in pairs. Only the two ends of the
interval of angular indices contribute to \eqref{A:flux}.

For a solution in $\mathcal D_0$
the two endpoint values agree, and they must vanish since each
tends to zero at infinity. For an $L^2$ eigenfunction the obstacle
is precisely that membership in $\mathcal D_0$ is unknown.
We next recover the vanishing of the endpoint expression by
regularizing at two radii.

\section{Two-scale convolution}\label{A:two}

Choose $K>4$ sufficiently large that for all small $\rho$ each point
with $r>(K-1)\rho$ has an embedded Euclidean disk of radius $3\rho$
centered there. In a cone end this follows by dilation to unit radial
distance and compactness of the circle at that distance. One can
first take a larger coordinate disk and shrink it by a factor of four,
so a shorter competing path cannot exit the original disk. Away from
the ends use a finite cover of the compact remainder. Set $L>K+6$ and
\[
 \mathcal U_\rho=\{r>K\rho\},\qquad B_\rho=\{r\ge L\rho\}.
\]
For a smooth nonnegative radial kernel $\kappa$ supported in the open
unit disk, of Euclidean integral one, set
$\kappa_\rho(y)=\rho^{-2}\kappa(y/\rho)$. In the flat disk of each
$x\in\mathcal U_\rho$ put
\[
 S_\rho h(x,\theta)=\int_{\mathbb R^2}\kappa_\rho(y)h(x-y,\theta)\,dy .
\]
Use zero outside $\mathcal U_\rho$. The angular coordinate is parallel
in the chart. Radial symmetry makes the formula chart independent.

\begin{lemma}\label{A:smooth}
For fixed $h\in L^2$,
\begin{align}
 \|S_\rho h\|_2&\le\|h\|_2,\qquad
 \|\nabla_xS_\rho h\|_{L^2(\mathcal U_\rho)}
       \le C\rho^{-1}\|h\|_2, \label{A:schur}\\
 \|S_\rho h-h\|_2+
 \rho\|\nabla_xS_\rho h\|_{L^2(\mathcal U_\rho)}
       &\longrightarrow0 . \label{A:small}
\end{align}
If $g\in L^2$ is supported in $B_\rho$ and $D_\lambda g\in L^2$
distributionally, then
\begin{equation}\label{A:comm}
 S_\rho g\in\mathcal D_0,\qquad D_\lambda S_\rho g=S_\rho D_\lambda g.
\end{equation}
For $u\in\mathcal D_0$ and $b\in L^2$ supported in $B_\rho$,
\begin{equation}\label{A:transfer}
 \langle A_mu,S_\rho b\rangle
 =\langle A_mS_\rho u,b\rangle_{B_\rho}.
\end{equation}
On the right $A_m S_\rho u$ uses derivatives in $\mathcal U_\rho$
only. Equivalently, one may first multiply $S_\rho u$ by a smooth
base cutoff supported in $\mathcal U_\rho$ and equal to one on
a neighborhood of $B_\rho$. For fixed $\rho$ the right side
extends to a bounded functional of
$u\in L^2$, of norm at most $C\rho^{-1}\|b\|_2$.
\end{lemma}
\begin{proof}
The row mass of the kernel is at most one. Any contributing source
point has $r>(K-1)\rho$, so the contributing targets are in its
Euclidean disk of radius $\rho$. Along the reverse segment parallel
transport is inverse and preserves angular measure. Consequently the
column mass is at most one as well. The two analogous integrals of the
absolute derivative kernel are bounded by
$\rho^{-1}\|\nabla\kappa\|_1$. These statements use unnormalized area
for integration of the kernel, with the same global normalization on
the two sides of the norm inequalities. Schur's estimate proves
\eqref{A:schur}. Compactly supported smooth functions satisfy
\eqref{A:small} by ordinary local convolution, and density gives
the assertion for each fixed input. The estimates use derivatives only
inside $\mathcal U_\rho$.

For inputs supported in $B_\rho$ the output is supported where
$r\ge(L-1)\rho$, away from the cutoff. In particular its horizontal
derivatives extend by zero, so Lemma~\ref{A:domain} applies. The
distribution $D_\lambda g$ has the same support restriction as $g$.
Commutation with the spatial convolution is local, since $X$ has
coefficients independent of $x$ in flat coordinates. This proves
\eqref{A:comm}.

For \eqref{A:transfer}, swap the two base points using the radial
kernel and reverse transport. Every point contributing to the integral
lies strictly inside $\mathcal U_\rho$, because one point belongs
to $B_\rho$. The result is
$\langle S_\rho A_mu,b\rangle_{B_\rho}$. On $B_\rho$, the angular
projection and $Y$ commute with the convolution. The claimed extension
follows from \eqref{A:tailbound} and \eqref{A:schur}. No global
self-adjointness assertion for the cutoff convolution is needed.
\end{proof}

\begin{proposition}[Critical compactness]\label{A:compact}
Along a sequence $\varepsilon\downarrow0$, suppose $g_\varepsilon$
is supported in $B_\varepsilon$ and
\begin{equation}\label{A:hyp}
 \|g_\varepsilon\|_2\le a,\qquad
 \|D_\lambda g_\varepsilon\|_2\le b\varepsilon,\qquad
 g_\varepsilon\rightharpoonup w\quad\text{in }L^2
\end{equation}
with fixed $a,b,\lambda$ and distributional derivatives. Then
$w\in\mathcal D_0$, $Xw=i\lambda w$, $Yw=0$. Moreover $w=0$ if
$\lambda\ne0$.
\end{proposition}
\begin{proof}
Put $w^\varepsilon=S_\varepsilon g_\varepsilon$. By the preceding lemma
\[
 w^\varepsilon\in\mathcal D_0,\quad
 \|w^\varepsilon\|_2\le a,\quad
 \|\nabla_x w^\varepsilon\|_2\le Ca/\varepsilon,\quad
 \|D_\lambda w^\varepsilon\|_2\le b\varepsilon .
\]
We also have $w^\varepsilon\rightharpoonup w$. Indeed, on fixed
compactly supported smooth tests we can transfer the convolution
by symmetry inside the regular region, and then apply \eqref{A:small}.
Use density and the uniform bound to extend to all tests.
Thus $Xw=i\lambda w$ distributionally.

\smallskip
\noindent\emph{Individual modes.}
The point of the coefficient estimate in
\cite[Lemmas~3.1 and~3.3]{OpenAIWM} is that a fixed mode can be
controlled before the full horizontal derivative is known to exist.
There a spatial cutoff near the tips is used for a bounded
eigenfunction. Here we apply the estimate to the regularized
averages. The $O(\varepsilon)$ transport error pays for the
$O(\varepsilon^{-1})$ cost of one derivative.
With $e_m(u)=\|\nabla_xu_m\|_2^2+\|\nabla_xu_{m+1}\|_2^2$,
\eqref{A:bilinear} on the diagonal gives
\[
 \tfrac12 e_m(w^\varepsilon)
 \le 2Cab+|\lambda|a\sqrt{e_m(w^\varepsilon)}.
\]
The coefficient of the second term follows from
$\|Pu_m\|_2=\|\nabla_xu_m\|_2/2$. Hence each mode is bounded in
$\mathcal D_0$. A diagonal extraction gives, for every integer $m$,
\[
 (w^\varepsilon)_m\rightharpoonup w_m\quad\text{in }\mathcal D_0.
\]
The image of each mode projection is weakly closed, and the first
coordinate of the graph limit is fixed by the $L^2$ weak limit.
There is no summable bound over $m$ at this stage.

\smallskip
\noindent\emph{The two limits.}
Use \eqref{A:bilinear} with $u=w^\varepsilon$ and $z=w^\delta$,
where $\varepsilon<\delta$ are members of the extracted sequence.
The first term on the right is bounded in modulus by
$Cab\varepsilon/\delta$. The second is, by \eqref{A:comm} and
\eqref{A:transfer},
\[
 \langle A_m S_\delta w^\varepsilon,D_\lambda g_\delta\rangle_{B_\delta}.
\]
For fixed $\delta$ this is continuous under weak $L^2$ convergence
in $w^\varepsilon$. Every other pairing uses only two fixed angular
indices and a fixed second argument or a fixed first argument. Taking
$\varepsilon\downarrow0$ therefore yields
\begin{align*}
 \tfrac12\sum_{j=m}^{m+1}
 \langle\nabla_x w_j,\nabla_x(w^\delta)_j\rangle
 ={}&\langle A_m S_\delta w,D_\lambda g_\delta\rangle_{B_\delta}\\
 &+\langle i\lambda w_{m+1},P(w^\delta)_m\rangle\\
 &+\langle Pw_m,i\lambda(w^\delta)_{m+1}\rangle .
\end{align*}
The absolute value of the first term is at most
$b\delta\|\nabla_xS_\delta w\|_{L^2(\mathcal U_\delta)}$, which tends
to zero by \eqref{A:small} since $w$ is now fixed. Let $\delta\downarrow0$
along the same sequence. We obtain
\begin{equation}\label{A:endpoint}
 e_m(w)=4\operatorname{Re}\langle i\lambda w_{m+1},Pw_m\rangle .
\end{equation}
In particular we have not interchanged a pair of simultaneous weak
limits with an inner product.

\smallskip
\noindent\emph{A discrete maximum principle in angular frequency.}
Let $a_j=\|\nabla_x w_j\|_2$. Each mode belongs to $\mathcal D_0$,
so $4\|Pw_m\|_2^2=a_m^2$. Completing the square in
\eqref{A:endpoint} gives
\begin{equation}\label{A:square}
 a_{m+1}^2+\|2Pw_m-i\lambda w_{m+1}\|_2^2
      =\lambda^2\|w_{m+1}\|_2^2 .
\end{equation}
In particular $a_j\le|\lambda|\|w_j\|_2\to0$ as $|j|\to\infty$
by angular Parseval for $w\in L^2$. Projecting the distributional
equation $Xw=i\lambda w$ onto mode $m+1$ gives the $L^2$ identity
\[
             i\lambda w_{m+1}=Pw_m+Qw_{m+2}.
\]
Inserting this in \eqref{A:endpoint} cancels $a_m^2$ and gives
\begin{equation}\label{A:max}
 a_{m+1}^2=4\operatorname{Re}\langle Qw_{m+2},Pw_m\rangle
               \le a_m a_{m+2}.
\end{equation}
Thus $a_j$ is log-convex in the multiplicative sense. Equivalently
$b_j=a_j^2$ satisfies $b_j^2\le b_{j-1}b_{j+1}$. In particular
$\Delta_{\mathbb Z}b_j=b_{j-1}-2b_j+b_{j+1}\ge0$ by the
arithmetic--geometric mean inequality. We use the elementary
Liouville principle for a nonnegative subharmonic sequence on
$\mathbb Z$ vanishing at both ends. If any $b_j$ were positive, a
positive maximum would be attained.
Both neighbors of a maximizer would have to attain the same value.
Iteration contradicts decay at infinity. Thus every $a_j$ vanishes.
The Fourier partial sums now converge to $w$ in $\mathcal D_0$,
since their horizontal gradients vanish and they converge in $L^2$.
In particular $Yw=0$, and the projected equation forces $w=0$
when $\lambda\ne0$.
\end{proof}

\begin{remark}[Quantitative propagation in the angular index]\label{A:qprop}
Log-convexity gives a multiplicative bound between any two
indices. For $k<j<\ell$ we have
\[
 b_j\le b_k^{(\ell-j)/(\ell-k)}\,b_\ell^{(j-k)/(\ell-k)} .
\]
Indeed, if $b_j>0$, the inequality $b_i^2\le b_{i-1}b_{i+1}$
propagates positivity to the whole interval, and the successive
differences of $\log b_i$ are nondecreasing. Comparing the two
average slopes of $\log b$ proves the claim. The case $b_j=0$
is immediate. Subharmonicity also makes the differences
$b_{j+1}-b_j$ nondecreasing.
Comparing the average slopes on $[k,j]$ and $[j,\ell]$ yields
\begin{equation}\label{A:propagation}
             b_j\le\frac{\ell-j}{\ell-k}b_k+
                      \frac{j-k}{\ell-k}b_\ell
              \qquad(k<j<\ell).
\end{equation}
For a positive integer $h$, suppose $b\le M$ on $[j-h,j+h]$ and
$b_j\ge M-\eta$.
Then $b_{j\pm h}\ge M-(h+1)\eta$. To get the right endpoint take
$k=j-1$, $\ell=j+h$ and bound $b_{j-1}$ by $M$. Reflect the
indices for the other endpoint. This estimate concerns the
propagation of a near maximum in the mode index.
\end{remark}

\begin{remark}[An alternative proof using the $SO(2)$ weights]\label{A:weights}
One can instead drop the square in \eqref{A:square} and sum to obtain
$\sum_j a_j^2\le\lambda^2\|w\|_2^2$. This places $w$ in $\mathcal D_0$
by Lemma~\ref{A:domain}. Summing the full identity now gives
\[
 \|Xw\|_2^2+\|Yw\|_2^2
 +\sum_m\|2Pw_m-i\lambda w_{m+1}\|_2^2
 =\lambda^2\|w\|_2^2 .
\]
Since $Xw=i\lambda w$, the first term exhausts the right side.
Thus $Yw=0$ and
$2Pw_m=i\lambda w_{m+1}$, $2Qw_m=i\lambda w_{m-1}$.
For $\lambda\ne0$, the equality $\|Pw_m\|_2=\|Qw_m\|_2$ gives
$\|w_{m+1}\|_2=\|w_{m-1}\|_2$ for every $m$. A two-periodic
square-summable sequence on $\mathbb Z$ vanishes.
\end{remark}

\section{From eigenfunctions to critical sequences}\label{A:average}

We now use OpenAI's cutoff on whole orbit segments
\cite[Section~5]{OpenAIE} and its phase-weighted average
\cite[Section~4, Eqs.~(15)--(20)]{OpenAIWM}. We measure the
discarded part by its $L^2$ mass. For fixed $f\in L^2$, write
\[
 \omega_f(h)=\sup_{\nu(E)\le h}\|f\mathbf 1_E\|_2 .
\]
Absolute continuity of the integral of $|f|^2$ implies
$\omega_f(h)\to0$ as $h\downarrow0$.

\begin{lemma}\label{A:good}
Let $f\in E_\lambda(U)$ and fix $0<s<1$. For all sufficiently small
$0<\varepsilon<s$ there exists $g_\varepsilon$ supported in
$B_\varepsilon$ with
\begin{align}
 \|g_\varepsilon\|_2&\le\|f\|_2,\qquad
 \|g_\varepsilon-f\|_2\le\omega_f(C_0s),\label{A:mass}\\
 \|D_\lambda g_\varepsilon\|_2
 &\le 2s^{-1}\omega_f(C_0s)\varepsilon .\label{A:der}
\end{align}
Here $C_0$ depends only on the surface and the fixed cutoff constant.
\end{lemma}
\begin{proof}
Set $T=s/\varepsilon$ and on the conull set of complete trajectories let
\[
 G_\varepsilon=\{z:\min_{0\le t\le T} r(\Phi_tz)>L\varepsilon\}.
\]
Time continuity gives measurability by a countable dense set of times.
The distance along a unit-speed trajectory is $1$-Lipschitz. Thus every
trajectory failing the condition visits $\{r\le(L+1)\varepsilon\}$ at
one of at most $2+T/\varepsilon$ mesh times. Invariance and
\eqref{A:tube} imply $\nu(G_\varepsilon^c)\le C(\varepsilon^2+s)\le C_0s$.

Write $a_\varepsilon=f\mathbf1_{G_\varepsilon}$. Use the Bochner integral
\begin{equation}\label{A:bochner}
 g_\varepsilon=\frac1T\int_0^T e^{i\lambda t}U_{-t}a_\varepsilon\,dt .
\end{equation}
For each fixed $t$, the integrand is supported on
$\Phi_tG_\varepsilon\subset B_\varepsilon$. This is a closed support
condition in $L^2$, preserved by integration. As
$e^{i\lambda t}U_{-t}f=f$, contraction gives \eqref{A:mass}.
Differencing the endpoints of the translated time interval gives
\[
 D_\lambda g_\varepsilon=
 (a_\varepsilon-e^{i\lambda T}U_{-T}a_\varepsilon)/T.
\]
Subtracting the same expression for $f$, which is zero, proves
\eqref{A:der}. The indicator has never been differentiated.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A:main}]
For fixed $s$, take a weakly convergent subsequence of the averages in
Lemma~\ref{A:good}, with limit $w_s$. The constant in
\eqref{A:der} need not stay bounded as $s\downarrow0$.
Proposition~\ref{A:compact} applies before that limit. Weak lower
semicontinuity gives
\[
 \|f-w_s\|_2\le\omega_f(C_0s).
\]
If $\lambda\ne0$ then $w_s=0$ for every $s$, proving $f=0$ on
letting $s\downarrow0$. At zero frequency, both horizontal derivatives
of $w_s$ vanish. Passing in distributions by $L^2$ convergence shows
$\nabla_xf=0$ locally in every oriented flat chart.

On a connected flat disk, Fubini and the distributional constant
function criterion give $f(x,\theta)=a(\theta)$ almost everywhere.
For instance, test first against a countable family dense in the
space of compactly supported spatial tests and then against angle
functions. On overlapping disks these angular functions agree in
$L^2(\sigma)$ after the change of frame. Detouring in punctured cone
disks shows that the regular surface is connected. Continuing the
local angular data along paths gives an
$H$-invariant function in a single base frame. Conversely, any such
function extends by parallel transport independently of the path.
Here the datum in the base frame is the common angular coefficient of
a disk, not a trace on a fiber of measure zero. Countably many charts
suffice, and $H$ is countable as an image of the fundamental group of
a finitely punctured compact surface. The extension is invariant under
the flow, since directions move by parallel transport. Its norm is
unchanged by the normalized base integral.

The rotation action is strongly continuous on $L^2(\sigma)$, so
invariance under $H$ is invariance under its closure. If this closure
is the circle only constants remain. Otherwise it is cyclic of some
finite order $q$, and $e^{iq\theta}$ is a nonconstant invariant in
the base frame.

For clarity, the spectral criterion used here follows from a compact
operator argument. If the flow is ergodic but its product with itself
has a nonconstant invariant kernel, subtract the mean of that kernel.
Its two marginals now vanish by ergodicity. The associated integral
operator gives a nonzero Hilbert--Schmidt operator $K$ on the
mean-zero space commuting with $U_t$. A positive eigenvalue of $K^*K$
has a nonzero finite-dimensional eigenspace invariant under every
$U_t$. Simultaneous diagonalization and continuity give a character
$t\mapsto e^{i\lambda t}$ there. Conversely, a nonconstant eigenfunction
$f$ makes $f(z)\overline{f(z')}$ an invariant nonconstant kernel.
This proves the asserted equivalences.
\end{proof}

\section{Billiard descent and return times}\label{A:descent}

\begin{proof}[Proof of Corollary~\ref{A:polygon}]
Glue two copies of the closed polygon with opposite orientations by
the identity on corresponding sides. At an open side reflect the second
copy across its supporting line to obtain a flat chart. At a vertex of
interior angle $\beta$ this gives a cone of angle $2\beta$, including
when $\beta>\pi$. Mark every vertex on the double, even when
$\beta=\pi$. The resulting compact oriented cone surface satisfies
the hypotheses of Theorem~\ref{A:main}.

A geodesic crossing the seam projects to the elastic reflection
$v\mapsto v-2(v\cdot n)n$ for a unit side normal $n$. On each finite
time interval a complete regular trajectory stays a positive distance
from the vertices. A finite subdivision places each short piece inside
a disk meeting at most one side, where the developed trajectory is
straight. Hence it has only finitely many crossings unless it runs
along a seam. Such tangent trajectories form a null set, as may be
seen by testing the seam and its tangent directions at rational times
within any interval of tangency. Vertex hits are already excluded by
Lemma~\ref{A:flow}.

The folding map on position and velocity in the two interiors pushes
the normalized Liouville probability to the billiard probability.
It intertwines the two flows, so pulling back an eigenfunction is an
isometry and proves absence of nonzero time frequencies downstairs.
A pulled-back invariant is spatially constant in each interior. Since
both copies project to the same billiard function, the two angular data
coincide in the original polygon coordinates. The seam charts force
$a(v)=a(S_iv)$ for every linear side reflection $S_i$. Conversely,
this condition gives invariance along every regular finite segment
after choosing representatives on a common conull set for the countable
reflection group.

If $\beta/\pi$ is irrational for some vertex, the two adjacent
reflections generate a rotation of irrational angle relative to
$2\pi$. Its powers are dense and only constants are invariant.
If all angles are rational multiples of $\pi$, successively following
the boundary shows that every side line forms a rational multiple
of $\pi$ with the first. Measure angles from this line and take a
common denominator $q$. The function $\cos(2q\theta)$ is invariant
under every side reflection and is nonconstant. The spectral
criterion in the proof of Theorem~\ref{A:main} now gives the claim.
\end{proof}

\begin{corollary}\label{A:return}
Let $T$ be the first-collision map on inward pointing states $z=(p,v)$
on open sides of $\Omega$, and let $\tau(z)>0$ be the free flight time.
With $n_p$ the inward unit normal, use the flux measure
$d\eta=(v\cdot n_p)\,ds(p)\,d\sigma(v)$, where $ds$ is arclength.
For $\lambda\ne0$ the only almost everywhere finite measurable solution
of
\[
 F(Tz)=e^{i\lambda\tau(z)}F(z)
\]
is zero almost everywhere.
\end{corollary}
\begin{proof}
For fixed $p$ the directions that first hit a vertex form a finite set.
Off these and the tangent directions, the map is locally invertible
on each smooth branch. To check preservation of flux, observe that
the Jacobian of
$(p,v,t)\mapsto(p+tv,v)$ is $v\cdot n_p$ in inward coordinates,
and reflection preserves angular measure and the absolute normal
component. More explicitly, for each pair of open sides, first
parameterize the same flight segment by forward time from one side
and backward time from the other. The two time variables differ by
a reversal and a translation depending on the segment. The absolute
time Jacobian is one, which gives the flux identity on that branch.
Thus iterates hitting the exceptional set are null. For each
$n\ge1$, almost every point of $\{\tau\ge1/n\}$ returns to this set
infinitely often in both directions by recurrence for the finite
flux measure. Taking the union over $n$ proves that the sum of the
successive flight times diverges in both directions almost everywhere.
Interior states
have a unique most recent collision almost everywhere, since the
polygon is bounded. These coordinates identify the flow with the
suspension of $T$ of roof $\tau$ and measure proportional to
$d\eta\,dt$ on $0<t<\tau(z)$.

A nonzero measurable solution can be normalized to $F/|F|$ where
nonzero, and set to zero elsewhere. The resulting function $F_0$
still satisfies the equation and has
$0<\int\tau|F_0|^2\,d\eta<\infty$. Indeed $\tau$ is positive and
bounded by the diameter, and $\eta$ is finite. In flight coordinates
$e^{i\lambda t}F_0(z)$ then defines a nonzero eigenfunction, contrary
to Corollary~\ref{A:polygon}.
\end{proof}

\begin{remark}
This conclusion uses the physical time $\tau$, which need not have
a positive lower bound. It makes no assertion of weak mixing for the
discrete collision map. Nor does the billiard section with all
directions retained as part of the state generally form a finite interval
exchange.
\end{remark}

\section{An alternative geometric argument}\label{A:appendix}

There is a geometric alternative to the last step of
Remark~\ref{A:weights}. Starting at the point where the energy
identity gives $Yw=0$ and $Xw=i\lambda w$, one can exclude nonzero
frequencies using only affine holonomy.

\begin{lemma}\label{A:translation}
The orientation-preserving affine holonomy of $M^\circ$ contains a
nonzero pure translation.
\end{lemma}
\begin{proof}
By continuation of Euclidean charts on the universal cover there is
a developing map $D:\widetilde M^\circ\to\mathbb R^2$, locally an
isometry, with $D(\gamma p)=R_\gamma D(p)+b_\gamma$. If the affine
holonomy contained no nonzero translation, the linear-part map on
that subgroup would be injective. As $SO(2)$ is abelian, the affine
holonomy would be abelian too. Any nonidentity element would be a
rotation with a unique fixed point $p_*$, necessarily fixed by all
commuting elements. For the trivial group take any $p_*$.
The function $R=|D-p_*|$ would descend and be $1$-Lipschitz for
the length distance on $M^\circ$. This distance has finite diameter,
since a compact core can be covered by finitely many regular disks,
each cone end has bounded intrinsic diameter, and one can join fixed
reference points of these finitely many regions by paths. Hence
$H_*=R^2$ is a smooth function on $M^\circ$ with
$\Delta H_*=4$ and $|\nabla H_*|\le2\sup R$.
Choose radial cutoffs $\chi_\rho$ vanishing within $\rho$ of each
tip and equal to one beyond $2\rho$, with gradients bounded by
$C/\rho$. By \eqref{A:tube}, $\|\nabla\chi_\rho\|_1=O(\rho)$.
Integration by parts yields
\[
 4\int\chi_\rho\,d\mu
 =-\int\nabla\chi_\rho\cdot\nabla H_*\,d\mu=O(\rho),
\]
whereas the left side tends to four.
\end{proof}

Suppose $Xw=i\lambda w$ and $Yw=0$ with $w\in\mathcal D_0$.
In flat coordinates $\nabla_xw=i\lambda v_\theta w$. For almost all
$\theta$, the function $e^{-i\lambda v_\theta\cdot x}w(x,\theta)$
is constant on each connected disk. On the universal cover the same
developing coordinates can be used throughout. The local angular
coefficients coincide on overlapping disks, hence give one coefficient
$a\in L^2(\sigma)$ on the connected cover. This uses a countable atlas,
and requires neither injectivity of $D$ nor global square integrability
on the cover. For a deck transformation acting by translation by
$b\ne0$, descent now gives
\[
 (e^{i\lambda b\cdot v_\theta}-1)a(\theta)=0
 \quad\text{for almost every }\theta .
\]
When $\lambda\ne0$ only finitely many directions satisfy
$\lambda b\cdot v_\theta\in2\pi\mathbb Z$. Thus $a=0$ almost
everywhere, proving the desired vanishing.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\renewcommand{\bibliofont}{\fontsize{9}{11}\selectfont}

\end{document}